\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\HH}{\operatorname{Homeo}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\F}{\mathbb F_2}

\newcommand{\Z}{\mathbb Z}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max\\ Gemini~4 Neon (Google) at extra high effort}
\date{December 2026}
\title{The space of unparametrized collars of a boundary is the classifying space of its concordance group}
\hypersetup{pdftitle={The space of unparametrized collars of a boundary is the classifying space of its concordance group},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max; Gemini 4 Neon (Google) at extra high effort}}
\begin{document}
\maketitle
\begin{abstract}
Fix an o-minimal expansion of a real closed field. For a compact definable pair $(X,B)$ in which $B$ has a strict collar, the space of collars of $B$ with product coordinates is contractible, and the space of unparametrized collars is the classifying space of the concordance group of $B$; the same holds for jointly piecewise linear families. For the torus $T^d$, $d\ge6$, the fundamental group of the latter space is a sum of copies of $\mathbb F_2$, one for each nonzero vector of $\mathbb Z^d$. For every compact connected piecewise linear manifold $M$ of dimension at least six, positive stabilization identifies $\pi_0$ of the concordance group with $\pi_2$ of the PL Whitehead spectrum of $M$, which is determined by the three-skeleton of any triangulation; in dimension five, stabilization is onto. For a closed connected topological manifold $Y$ of dimension at least five, allowing the attaching map at the bottom of $Y\times[0,1]$ to collapse fibres does not change the components of the homeomorphisms fixing the top. Parametrizations of a fixed cone that fix its base and vertex form a contractible space, and on a cylinder over a closed PL manifold, with its ends marked, collapsing the bottom to a point has the concordance group as homotopy fibre on definable automorphisms.
\end{abstract}
\section{Which collar is being chosen?}
A neighborhood of a boundary can come with a parametrization, with only its outer face marked, or with a projection to the boundary. The three choices have different automorphism groups. Grothendieck compares them in the Additif to \emph{Esquisse d'un programme} \cite[parts I--II]{Gro}. We compute the space in part I(b) for a precise meaning of a family of neighborhoods.

Fix an o-minimal expansion of a real closed field $K$ and put $I=[0,1]_K$. Compact definable sets in the following statements are closed and bounded. A \emph{strict collar} of a closed subset $B$ in a compact definable set $X$ is a definable embedding $c:B\times I\to X$ satisfying $c(b,0)=b$. Its image off the upper face is open in $X$, and it extends across that face to a product embedding on $B\times[0,2]$. A simplex of collars is such an embedding over an affine parameter simplex. Both the inverse on its image and the extension are required on total spaces, and the collar off its upper face is relatively open there. Let $E$ denote the resulting simplicial set. In $U$ a simplex records the image and the image of the upper face of a simplex of $E$. In particular this definition tests parametrizability over the whole simplex.

Let $G=P_{\rm def}(B)$ denote the simplicial group of definable homeomorphisms of $B\times I$ fixing the bottom pointwise and preserving the upper face setwise. All group simplices preserve the simplex parameter. Write $BG$ for the classifying space of this simplicial group. For a finite PL pair use instead maps on the entire parameter product that are jointly PL, with jointly PL inverses on their images, and write $G=P_{\rm PL}(B)$ in this convention.
\begin{theorem}\label{thm-concordance-collars}
In the definable and jointly PL conventions, for every pair $(X,B)$ admitting a strict collar in the corresponding category, $|E|$ is contractible and $|U|\simeq BG$. In particular $\pi_1(|U|)\cong\pi_0 G$. For the finite torus model $B=T^d$, $d\ge6$, the latter group is
\[
                   \bigoplus_{0\ne v\in\Z^d}\F .
\]
The torus calculation also holds for continuous real concordances and real PL concordances with jointly PL isotopies.
\end{theorem}
Thus product coordinates can vary in a contractible space while the images of those very products support essential loops. In this statement the torus group is the classical Hatcher--Wagoner group, in the form recorded by Courte and Porcelli \cite[\S6.2, (6.12) and Lemmas 6.16--6.17]{CP}. The contribution here is its identification as the obstruction to forgetting the coordinates. For any closed connected real topological $d$-manifold, $d\ge5$, arbitrary bottom attachments on its cylinder have precisely the components of the top-fixed homeomorphisms (Theorem~\ref{thm-unrestricted-attachment-components}). For a compact connected smooth or PL manifold of dimension five, with the entire spatial side fixed when its boundary is nonempty, positive stabilization realizes every stable component (Proposition~\ref{prop-concordance-five-stable}). 

Write $CB=(B\times I)/(B\times\{0\})$, with vertex $o$ and distinguished base $B$ at radius one. For the empty base we adjoin a single vertex. The distinction on the conical side of the construction takes the following form.
\begin{theorem}\label{thm-concordance-cones}
For any compact definable $B$, the parametrizations of a fixed cone fixing its base pointwise and its vertex form a contractible simplicial space. With the base preserved setwise the space has the homotopy type of $\HH_{\rm def}(B)$. On the cylinder of a closed PL manifold, the map on definable automorphisms induced by collapsing the bottom face has homotopy fibre $P_{\rm def}(B)$ when the two ends in the domain and the vertex and base in the target are distinguished setwise.
\end{theorem}
For the torus these markings on the outer face can be recovered from the space with the vertex distinguished. Indeed the complement of the vertex is the manifold with boundary $B\times(0,1]$, whose boundary is intrinsic (the interior and boundary local homology groups differ). Thus the torus also obstructs the proposed equivalence of the unrigidified categories on a single automorphism space.

\section{Proof overview}
Lashof's proof of uniqueness, published by Armstrong \cite[Theorem 2, pp.~123--124]{Arm}, compares two collars by sliding one into the other. Waldhausen, Jahren and Rognes already extend this argument to parametrized TOP and PL manifold collars \cite[p.~8, before Definition 1.1.3]{WJR}. Here the explicit construction works for compact collared definable pairs, without a manifold assumption, over arbitrary o-minimal real closed fields, and for jointly PL families. We insert a strip from a fixed collar and push the remaining part of the moving collar out of its way. A piecewise-linear depth change makes the construction joint in the new parameter. The free action on the space of coordinates then identifies the homotopy type of its orbit space. On the cone side, an automorphism fixing its outer face can be confined to an arbitrarily small neighborhood of the vertex by radial dilation.

\section{Inserting a strip}
A collar provides room to move the whole ambient pair before putting a new strip in front of the old collar.
\begin{proof}[Proof of Theorem~\ref{thm-concordance-collars}, geometric part]
Choose a reference collar $e$ on $B\times[0,2]$, and put $a=1/4$. For $s\in I$ construct an embedding $Q_s:X\to X$ which is the identity outside its open part of depth less than one and which increases the depth $r$ within it according to
\[
              \lambda_s(r)=\min\{r+as,(1+r)/2\}\qquad(0\le r\le1).
\]
This fixes $r=1$ and has inverse $v\mapsto\max\{v-as,2v-1\}$ on $[as,1]$. On the extension beyond depth one use the identity. Thus the two ambient formulas paste on the closed collar and the complement of its open interior. Its image omits exactly the strip of depths $0\le r<as$. Both maps are jointly PL in the two variables. At $s=0$ the map is the identity.

For a collar $d$ insert the strip by setting
\[
 D_s(d)(b,t)=
 \begin{cases}
 e(b,at),&0\le t\le s,\\
 Q_s(d(b,t-s)),&s\le t\le1 .
 \end{cases}
\]
The interface values both equal $e(b,as)$. Off the interface, the second image avoids the first since the latter lies entirely in the removed strip. Each restriction is an embedding. Their inverses agree on the interface and paste continuously on the two closed images. The collar interior is open: at the seam the inserted strip fills the side of depths below $as$, and the collar interior of $d$ fills a neighborhood on the $Q_s(X)$ side. This argument holds on total parameter spaces, since there too the pushed collar interior is a neighborhood of the pushed boundary. The formula for $s\le t$ extends to $t=2$ using the given extension of $d$ to height two. Thus the new collar is strict also when $s=1$. The two endpoint values are $d$ and the fixed subcollar $t\mapsto e(b,at)$.

For a parameter simplex apply the same formulas to its entire family. They commute with affine pullback, and the simplex prisms admit compatible finite subdivisions. In the PL case both regions $t\le s$ and $s\le t$ are polyhedral, and all composite maps in them are jointly PL; the inverse is PL by taking subdivisions on the two images. We therefore obtain a homotopy on realizations from the identity to a constant, including when $B$ is empty. No simultaneous choice of a shrinking width or numerical modulus of continuity enters this construction.

The right action of $G$ on $E$ by composition preserves extendibility: past the outer face continue a change of coordinates by the product of its upper-face map and the identity in the collar direction. Two parametrizations of the same marked image differ by a unique element of $G$, by composing one with the inverse of the other. Thus $U=E/G$ degree by degree. For completeness, the bisimplicial action nerve in bidegree $(p,q)$ is $E_q\times G_q^p$. For fixed $q$ the translation groupoid is a disjoint union, indexed by $U_q$, of groupoids with a unique arrow between any two objects in one orbit. Its nerve contracts onto these components. In the other direction projection to $G^p$ is a weak equivalence because $E$ is contractible. Iterating geometric realization (or using diagonals) therefore gives $|U|\simeq BG$. The universal simplicial group bundle gives the asserted fundamental group.
\end{proof}

\begin{proof}[Proof of the torus formula]
For a smooth real torus, (6.12) of \cite{CP} identifies the stable group with the additive group of Laurent polynomials over $\F$ modulo its constants. Their Lemma 6.17 identifies the unstable component group for $d\ge6$. Their argument invokes Hatcher's calculation. The forgetful comparison in Burghelea--Lashof \cite[Theorems 6.1--6.2, pp.~41--43]{BL} identifies these components with PL and TOP components, compatibly with composition. The finite Laurent monomials other than the constant give the displayed direct-sum basis. Shiota's relative Hauptvermutung and relative isotopy comparison \cite[Theorems 2.1 and 2.2 with the Complement to Theorem 2.2, Lemmas 1.2 and 3.3]{Shi} identify definable isotopy classes of homeomorphisms of a compact polyhedron fixing a subpolyhedron with the PL classes, over the chosen real closed field. Apply this to $D=B\times I$, with the bottom fixed and the top distinguished; the torus has a finite model over the rationals. Composition of representatives gives the group comparison.
\end{proof}

\section{Cones, projections and collapse}
The outer boundary normalization determines which Alexander contraction one may use.
\begin{proof}[Proof of Theorem~\ref{thm-concordance-cones}]
Choose one parametrization of the fixed cone that is the identity on its base. This identifies all other parametrizations with self-homeomorphisms of $CB$ fixing the vertex. If $h$ fixes the base pointwise, let $h_s$ on the subcone of radius $s>0$ be the conjugate of $h$ by dilation of radius $s$, and use the identity outside that subcone. At radius $s$ the formulas agree. In bounded linear cone coordinates the displacement of both $h_s$ and its inverse is at most the diameter of the subcone, which tends to zero with $s$. Hence $h_0=\id$ completes a definable contraction, uniformly in each finite parameter family. The empty cone convention also satisfies the assertion. If $h$ preserves the base setwise, put $a=h|_B$. The unique expression $h=k\,C(a)$ has $k$ base-fixed, where $C(a)$ acts by $a$ on each positive radius. This splits the underlying simplicial space as the product of the contractible factor and $\HH_{\rm def}(B)$. For $B=S^0$ the second factor has two components.

Evaluate a cylinder automorphism preserving its two ends at the upper end. Product extension splits this homomorphism to $\HH_{\rm def}(B)$. Its kernel fixes the upper end and interval reversal identifies this kernel with $G$. The underlying simplicial space is again a product by the section. On the cone, upper-face restriction is a homotopy equivalence by the preceding contraction. Both restrictions commute with collapse. The homotopy fibre of the collapse map is consequently the kernel $G$ up to weak equivalence.
\end{proof}
If a cylinder automorphism preserves projection to $B$, it has the form $(b,t)\mapsto (b,h_b(t))$. Every $h_b$ is increasing. Linear interpolation of $h_b(t)$ with $t$ gives a contraction relative to both ends, uniformly on simplex families. On the six-torus, the nonzero concordance class indexed by $(1,0,0,0,0,0)$ therefore cannot be represented by such a fibre-preserving automorphism.

\section{Outer faces in the compact-open topology}
Let $B$ be a closed connected real PL $d$-manifold. In the cone of radius two put $C=C_1B$ and $Y=B\times1$. A strict cone image is a closed cone from the original vertex to a compact face in $B\times(0,2)$, open away from that face and with an exterior collar. Its face is bicollared. The component of the complement of the face containing the vertex determines the cone image by taking its closure. Give the faces the quotient topology from the compact-open space of their locally flat parametrizations by $B$, modulo precomposition by $\HH(B)$.
\begin{proposition}\label{prop-concordance-outer}
For $d\ge4$ the standard face component has weak type $BP_{\rm TOP}(B)$. With a chosen parametrization its standard component has weak type $B\HH(B\times I\ \mathrm{rel}\ B\times\partial I)$. For $B=T^6$ a loop represented by rational semialgebraic faces survives every finite semialgebraic disk filling over any real closed field in which a finite triangulation is specified and a joint semialgebraic parametrization is supplied on each closed simplex. The image families on adjacent simplices must agree; the individual parametrizations need not.
\end{proposition}
\noindent\emph{Proof outline.} First lift face families to parametrizations, then extend them to ambient isotopies. The stabilizer is a concordance group with a contractible inner factor. A nontrivial torus component then gives the loop whose finite semialgebraic fillings are excluded by transfer.
\begin{proof}
On faces the infimum of uniform distance between parametrizations is a metric, inducing the quotient topology since the right action is isometric. It dominates Hausdorff distance and equal images define the same orbit. Over a compact parameter disk the tautological face family is closed, by Hausdorff continuity, and proper. Its projection is completely regular: nearby fibres admit homeomorphisms arbitrarily close to inclusion, by the quotient metric. The finite-dimensional base and local contractibility of $\HH(B)$ give a bundle by Chapman--Ferry \cite[Proposition 7.1, p.~605]{CF} and Edwards--Kirby \cite[Corollary 1.1]{EK}. Over a disk this bundle is trivial; over a parameter cylinder a trivialization can be adjusted by its initial discrepancy to agree with a prescribed initial lift. Thus forgetting the parametrization is a Serre fibration.

The group of homeomorphisms of the large cone fixing its vertex and outer base pointwise contracts by coning its support to the vertex, as in Theorem~\ref{thm-concordance-cones}. It acts on the face parametrizations. Chernavskii's small extension and covering isotopy theorems \cite[Theorem 1, pp.~1247--1248, and p.~1250]{Ch} apply to compact families: the ambient punctured cone has dimension at least five, the source is compact without boundary, and the embeddings are locally flat in codimension one. A locally flat chart has simply connected complementary half-balls. The extensions can be supported in a compact neighborhood of the track by the displacement function, and hence extended to the large cone. The orbit is open by small extension, and connected by contraction. The same holds for each orbit, so these are the components. The map to the parametrized orbit is a Serre fibration by covering isotopy. Its composite to the unparametrized orbit is therefore a Serre fibration.

For a fixed face, restriction of its stabilizer to the exterior shell is a split epimorphism onto $P_{\rm TOP}(B)$, the splitting extending the inner boundary value radially across $C$. Its kernel contracts by the same conical shrinking. For a marked parametrization the two independent factors are this contractible kernel and the homeomorphisms of the shell fixed at both ends. Taking singular complexes gives the classifying spaces asserted, since simplices on the orbit lift and two lifts differ by a unique simplex in the stabilizer.

Choose a nonidentity component in $P_{\rm PL}(T^6)$ by Theorem~\ref{thm-concordance-collars}. A representative on a rational simplicial shell may be taken rational. In a common rational ambient triangulation, perturb the source and target subdivision vertices to rational points in their carriers, using identical perturbations on the fixed end. Nonzero oriented simplex volumes retain their signs under sufficiently small perturbations throughout the motion; each carrier retains its boundary triangulation inductively and the resulting simplicial map has degree one on that carrier. The resulting maps are homeomorphisms and the conjugated map has rational pieces and stays in the initial TOP component. Cone its inner value to obtain an element of the face stabilizer. Contract this element in the ambient group. The orbit of the standard face is a rational semialgebraic loop; the boundary map of the orbit fibration recovers the original component. The local lifts over the two ends of the interval differ by the inner boundary value, and constant precomposition there provides a joint witness across the parameter seam. A real filling with local joint face witnesses would give a continuous disk in the orbit space, which is impossible. A finite semialgebraic filling over any real closed field would give a real one: fix the finite parameter complex, graph formulas for its families, local witnesses on the closed simplices and their inverses. To witness strictness over each simplex use finite semialgebraic triviality of the family of ambient marked pairs \cite[Theorem, p.~292]{Hardt}; choose and transport one cone chart and collar per triviality piece. All graph, compatibility, inverse, openness and continuity conditions for these fixed formulas are first-order over the rational data. Real closed field transfer carries existence of the finitely many coefficients to the reals.
\end{proof}

\begin{example}[Hausdorff-convergent outer faces]\label{ex-concordance-hausdorff-hairpin}
In $[-3,3]^2$ put $C_0=[-2,2]^2$ and for $0<s\le1/4$ adjoin to $C_0$ the rectangles $[1,2]\times[2,2+s]$ and $[-1,2]\times[2+s,2+2s]$. Each attaches along a boundary interval, giving a PL disk $C_s$ with the origin as cone point and an exterior collar. Vertical projection bounds the Hausdorff distances of the disks and of their boundaries by $2s$. Yet no continuous joint circle parametrization of the boundaries exists near zero. Indeed $(0,2)$ and $(0,2+s)$ tend to $p=(0,2)$. Their preimages would tend to the same preimage of $p$ under the limiting parametrization, by continuity of the inverse on the compact total space. A short closed arc around that preimage would, for all small $s$, contain both preimages and map inside the ball of radius $1/2$ about $p$. One boundary arc between the marked points passes through $(1,2)$ and the other through $(-1,2+s)$, contradicting that bound. Definable compactness proves the same statement for jointly definable parametrizations over every real closed field. This planar example leaves the Hausdorff-only six-torus filling problem open.
\end{example}

\section{Unrestricted attaching maps on a fixed cylinder}
Let $Y$ be a closed connected manifold and $V=Y\times I$. Write $G=\HH(V\ \mathrm{rel}\ Y\times1)$. Give $\mathcal R$ the compact-open topology on the continuous maps $q:V\to V$ fixing the top pointwise, mapping the bottom to itself, and restricting to a homeomorphism from its complement onto itself. Collapse of nontrivial fibres at the bottom is allowed. The following lemma treats the required presentation near any union of manifold boundary components.
\begin{lemma}\label{lem-concordance-attachment-fibres}
Let $Y$ be a union of boundary components of a compact manifold $V$. Suppose $q:L\times I\to V$ sends $L\times0$ into $Y$ and is a homeomorphism $L\times(0,1]\to V\setminus Y$. If $L$ is a compact metric ENR, every fibre of its bottom map $\varphi:L\to Y$ is nonempty and cell-like. For closed bounded definable $L,V,Y$ and a definable presentation of a definable manifold with boundary over an o-minimal real closed field, the fibres are definably contractible.
\end{lemma}
\noindent\emph{Proof outline.} A boundary half-ball contracts a sufficiently small neighbourhood of each bottom fibre inside any prescribed larger neighbourhood. In the definable case, a neighbourhood retraction turns this into a contraction of the fibre itself.
\begin{proof}
The image is closed and contains the dense complement, so $q$ and $\varphi$ are onto. Fix $y\in Y$ and an open neighborhood $O$ of $F=\varphi^{-1}(y)$ in $L$. Use definable neighborhoods throughout in the field case. Closedness of $\varphi(L\setminus O)$ gives a relatively open $U$ about $y$ with $\varphi^{-1}(U)\subset O$. The complement of
\[
 q\big((L\setminus\varphi^{-1}U)\times I\ \cup\ L\times[1/2,1]\big)
\]
is an open neighborhood of $y$; this uses only the closed-image property of (definably) compact sets. In it choose a boundary half-ball $W$ about $y$, with flat face equal to $W\cap Y$. For all small enough $\delta>0$ the compact slice $F\times\{\delta\}$ maps into $W$: the heights of points of $F\times I$ mapping outside $W$ form a closed set missing zero. Therefore $O'=\{b:q(b,\delta)\in W\}$ is an open neighborhood of $F$. Nullhomotope its inclusion into $O$ by sending $b$ to $q(b,\delta)$, contracting in the convex open half of the chart $W\setminus Y$, and applying $\mathrm{pr}_L q^{-1}$. At every stage the inverse belongs to $\varphi^{-1}U\times(0,1/2)$. This neighborhood condition in an ENR is the cell-like criterion \cite[\S1, pp.~273--274]{Sieb}; compare Lacher's mapping-cylinder criterion \cite[Theorem 2.2 and Corollary 2.4]{Lach}.

For definable data, triangulate the compact pair $(L,F)$ and subdivide until $F$ corresponds to a full subcomplex. On the open set where the sum of its vertex coordinates is positive, drop the other coordinates and divide by that sum. The surviving vertices span a simplex of the full subcomplex. This gives a definable neighborhood retraction to $F$. Use its domain as $O$ in the preceding construction, restrict the nullhomotopy to $F$ and then apply the retraction: this contracts $F$ in itself.
\end{proof}

\begin{theorem}\label{thm-unrestricted-attachment-components}
For every closed connected topological $d$-manifold $Y$, $d\ge5$, inclusion induces an isomorphism of component monoids $\pi_0G\longrightarrow\pi_0\mathcal R$. Each element of $\mathcal R$ is the endpoint of a continuous path otherwise lying in $G$. For $Y=T^6$ this group is $\bigoplus_{0\ne v\in\mathbb Z^6}\mathbb F_2$, and even unrestricted real attachments cannot join distinct components. Finite rational PL representatives of two distinct components cannot be joined by a semialgebraic path over any real closed field.
\end{theorem}
\noindent\emph{Proof outline.} Cell-like approximation assigns a nearby top-fixed homeomorphism to each singular attachment. Local contractibility makes its component independent of that choice and permits interpolation to the limiting map.
\begin{proof}
By Lemma~\ref{lem-concordance-attachment-fibres} all bottom fibres are cell-like. The others are points. Thus $q$ is a proper cell-like map, and so is its restriction to the entire manifold boundary. The approximation theorem of Siebenmann \cite[Theorem A(a), p.~271]{Sieb} applies since $\dim V=d+1\ge6$. Take a product metric and write $d_\infty$ for the uniform metric on maps. Given $\eta<1/2$, there is a homeomorphism $h$ with $d_\infty(h,q)<\eta$. It preserves both boundary components, since it preserves the boundary and is $\eta$-close to the identity on the top. Set $a=h|_{Y\times1}$ in $Y$-coordinates. Then $R(h)=(a^{-1}\times\id)h$ fixes the top and $d_\infty(R(h),q)<2\eta$, because $d_\infty(a^{-1},\id)=d_\infty(a,\id)$. In particular $\mathcal R$ lies in the uniform closure of $G$.

The subgroup of the ambient homeomorphism group preserving the boundary components is open, and $R$ retracts it continuously onto $G$. By Edwards--Kirby \cite[Corollary 1.1]{EK} the ambient homeomorphism group is locally contractible. After composing a small contraction with $R$, for each $\epsilon>0$ there is a $\delta>0$ such that a $\delta$-small member of $G$ joins the identity within its $\epsilon$-ball. If the contraction moves the identity, concatenate its path on the identity in reverse. Since $d_\infty(hg^{-1},\id)=d_\infty(h,g)$, there is a fixed $\rho>0$ for which any two elements of $G$ within $\rho$ lie in the same component. Assign to each $q\in\mathcal R$ the component of any approximating $g\in G$ within $\rho/4$. This is well defined and locally constant by the triangle inequality, so inclusion is injective on components.

For surjectivity take $\epsilon_j=2^{-j}$ and choose $\delta_j$ as above. From the closure of $G$ choose $g_j\in G$ such that
\[
 d_\infty(g_j,q)<\min\{\epsilon_j,\delta_1/4,\ldots,\delta_j/4\}.
\] The increment $g_{j+1}g_j^{-1}$ joins the identity inside the $\epsilon_j$-ball. Right multiplication by $g_j$ gives a path $g_{j+1}\leadsto g_j$ uniformly within $\epsilon_j$ of $g_j$. Concatenate these on $[2^{-j},2^{1-j}]$, and take $q$ at time zero. The distance from $q$ there is bounded by $2\epsilon_j$, proving continuity. This is the limiting-isotopy construction of the Complement to Theorem A \cite[p.~272]{Sieb}, with the top marking enforced. Composition is continuous and preserves the defining conditions of $\mathcal R$, so the component bijection respects its monoid structure.

After interval reversal $G$ is the usual concordance group and Theorem~\ref{thm-concordance-collars} gives the torus formula. Its PL classes have rational representatives by the perturbation in Proposition~\ref{prop-concordance-outer}. A semialgebraic path between two such representatives over a real closed field has a finite graph formula with a finite coefficient tuple. Joint continuity, the marked face conditions and continuous inverse on the positive-radius part in each slice are first-order conditions for that formula over the rational model. Transfer would give the same path over $\mathbb R$. Thus these representatives also remain separated in the indicated field models. Positive-time approximation above only constructs ordinary real paths.
\end{proof}

\begin{corollary}\label{cor-concordance-finite-attachment}
In the definable cylinder model, imposing zero-dimensional fibres on $\varphi$ yields precisely the simplicial group of top-fixed homeomorphisms.
\end{corollary}
\begin{proof}
A finite contractible fibre is a singleton by Lemma~\ref{lem-concordance-attachment-fibres}, so $q$ is bijective. For a simplex family its total map is a continuous definable bijection of closed bounded sets, hence has a continuous definable inverse. Conversely a top-fixed homeomorphism preserves the bottom and has singleton fibres. The dimension condition excludes genuine examples: on the circle represented by $[0,1]/(0\sim1)$, set $f_t(x)=t x+(1-t)\max(0,2x-1)$. This descends continuously; for $t>0$ its lift is strictly increasing with endpoint values $0,1$. The map $q([x],t)=([f_t(x)],t)$ belongs to $\mathcal R$ and collapses a half-circle at the bottom. Use a polygonal model with piecewise linear arc coordinate to obtain semialgebraic maps over the rationals. Products with closed manifolds give examples in the range of the theorem.
\end{proof}

\section{Components from dimension six}
The torus computation is an instance of a homotopy invariant of the boundary. In this section $M$ is a compact connected PL manifold, and $P(M)$ fixes $M\times0\cup\partial M\times I$ pointwise. For a finite homotopy type $K$, Waldhausen's group $\pi_2\operatorname{Wh}^{\rm PL}(K)$ is defined by the homotopy cofiber of assembly
\[
 A(*)\wedge K_+\longrightarrow A(K)\longrightarrow
        \operatorname{Wh}^{\rm PL}(K).
\]
Here $A$ is the algebraic $K$-theory spectrum of spaces. Thus the right side below has a definition for arbitrary finite complexes, including their skeleta.
\begin{theorem}\label{thm-concordance-stabilization}
If $\dim M\ge6$, positive stabilization and the parametrized $h$-cobordism theorem induce an isomorphism
\[
   \pi_0P_{\rm PL}(M)\xrightarrow{\cong}\pi_2\operatorname{Wh}^{\rm PL}(M).
\]
For any chosen finite triangulation $K$ of $M$, its three-skeleton computes the group on the right. Finite definable PL models of $M$ over any real closed field give the same component group. The assertion also applies to nonsmoothable $M$.
\end{theorem}
The reduction to a smooth neighborhood of a three-skeleton is due to Pedersen \cite{Ped} and is described by Hatcher \cite[\S3, after Theorem 3.1]{HatCon}. We spell out how the corrected obstruction sequence gives injectivity at the six-dimensional endpoint.

\noindent\emph{Proof outline.} We first use the corrected obstruction sequence to identify stabilization on smoothable manifolds. A smoothable three-handle neighbourhood surjects onto the unstable group and has the same stable group, so the natural square gives the general case.
\begin{proof}
For a connected space $Z$ put $\pi=\pi_1Z$ and
\[
 D(Z)=\operatorname{Wh}_1^+(\pi;\F\oplus\pi_2Z)
     =\big((\F\oplus\pi_2Z)[\pi]/(\F\oplus\pi_2Z)[1]\big)_\pi .
\]
The subscript means coinvariants for the diagonal action, with conjugation on group elements. Let $J(Z)$ be the image of Igusa's corrected map from $K_3(\Z[\pi])$ to $D(Z)$, including its framing coordinate. For $M$ smooth of dimension at least six Igusa gives an exact sequence of groups
\[
 0\longrightarrow D(M)/J(M)\longrightarrow \pi_0P_{\rm Diff}(M)
       \longrightarrow\operatorname{Wh}_2(\pi)\longrightarrow0
\]
\cite[\S8.a, Theorem 8.a.2]{Igu}, \cite[Theorem 3.1]{Igu3}.
For a nonempty boundary, Hatcher--Wagoner \cite[Part I, p.~9]{HW} allow a side isotopy $a_t$ starting at the identity. Use an inward smooth collar $(x,r)$ and a smooth cutoff $\rho(r)$ equal to one at the boundary and zero near the inner edge of the collar. Postcompose a concordance by the diffeomorphism $(x,r,t)\mapsto(a_{u\rho(r)t}^{-1}(x),r,t)$ on the collar, extended by the identity, for $u$ from zero to one. At $u=1$ the side is fixed. The bottom stays fixed, and maps already fixed on the side are stationary throughout. This continuous normalization applies also to isotopies of concordances. The realizing handles are supported in the interior.

Both outside groups for $M$ and for $M\times I$ identify under projection. The naturality of the full $J$ is also seen in Jahren's stable sequence \cite[Corollary 2.7]{Jah}. For the middle arrow use positive suspension with normalized end collars. Its bending coordinates are fixed once for all maps, so it respects composition. The critical points and labeled handle slides giving the first obstruction survive positive suspension, with the same signs \cite[Part I, Chapter I, \S5 and Chapter IV, \S1, p.~130]{HW}. For the second obstruction the positive quadratic coordinate gives the same transverse intersection curves with their transported framings, group labels and sphere classes. Equivalently the signed marked-lens invariant $(-1)^k\lambda_0$ commutes with positive suspension, which preserves the lower handle index $k$ \cite[\S4.2]{Igu3}. Thus the kernel isomorphisms furnished by the second obstruction commute as well. Both squares are stated in \cite[Lemma 2.13]{GN}. Exactness makes the middle vertical arrow an isomorphism. Iteration gives the stable smooth group. Burghelea--Lashof \cite[Theorems 6.1--6.2]{BL} compare the component groups of the smooth and jointly PL categories by the forgetful maps to TOP. These commute with stabilization, so the PL stabilization is an isomorphism on smoothable $M$.

We need two naturality facts when $M$ has no smoothing. The cofibers of the factorization of the unit through assembly give a natural sequence of spectra
\[
 \operatorname{Wh}^{\rm Diff}(*)\wedge Z_+
 \longrightarrow \operatorname{Wh}^{\rm Diff}(Z)
 \longrightarrow \operatorname{Wh}^{\rm PL}(Z)
\]
\cite[Definitions 1.3.2, 1.3.4]{WJR}. The first spectrum vanishes on homotopy groups through degree two: for $Z=*$ the groups in degrees zero and one of the smooth Whitehead spectrum vanish by rank and $\operatorname{Wh}_1(1)=0$. Its group in degree two is the stable component group of the disk, zero by the simply connected pseudo-isotopy theorem (or the smooth exact sequence above). The finite-cell filtration proves the assertion after smashing with $Z_+$. Consequently the smooth and PL Whitehead groups agree naturally in degree two. Jahren's functorial stable exact sequence has successive terms $\operatorname{Wh}_3(\pi)$, $D(Z)$, $\pi_2\operatorname{Wh}^{\rm Diff}(Z)$, $\operatorname{Wh}_2(\pi)$ and $0$. A three-connected map induces isomorphisms on the outside groups and on $D$, hence on the middle group by exactness. It follows that the degree-two PL Whitehead group is invariant under three-connected maps. Equivalently, the stable concordance functor takes a three-connected inclusion to a one-connected map by Hatcher \cite[Corollary 5.2]{HatCon}.

Take an absolute handle decomposition in increasing index and a compact codimension-zero neighborhood $N$ of the stage of handles through index three. Push the construction into the interior by a boundary collar if necessary. The triangulation handle decomposition and its dual are described in \cite[Proposition 6.9 and pp.~82--83]{RS}. The remaining handles have index at least four, so $N$ is connected and $N\to M$ is three-connected. The handles of $N$ relative to $\partial N$ have index at least $n-3\ge3$, giving $\pi_i(\partial N)\cong\pi_i(N)$ for $i=0,1$. The core has homotopy dimension at most three. It is smoothable: in the classical handle-by-handle smoothing theorem the obstruction to extending a smoothing over an index-$k$ handle lies in the group of smoothings of the $(k-1)$-sphere. For $k\le3$ these groups vanish. A collared handlebody realization gives the compatible smoothing up to its boundary \cite[Essay IV, Appendix B, pp.~210--211]{KS}.

The PL disjunction theorem \cite[Theorem 3.3]{GN} of Burghelea--Lashof--Rothenberg implies that extension by the identity from $N$ to $M$ is onto on components. Indeed its connectivity bound is $\min(2r-3,r+k-2,r+2)$ for $N$ $k$-connected and $N\to M$ $r$-connected, with $r\le n-4$. Take $r=2$ and $k=0$, giving zero. The relative homotopy groups in this condition are those of the inclusion $N\hookrightarrow M$.

Let $s_Y$ denote stabilization followed by the stable parametrized $h$-cobordism isomorphism \cite[Theorem 0.1, Definition 1.1.3(b), Remark 1.1.11]{WJR}. Its covariant map for a codimension-zero inclusion $j$ pushes a collared $h$-cobordism out along $j$. On automorphisms of the trivial cobordism this extends by the identity. Stabilization can use the same bending coordinates on the submanifold and on the ambient manifold. Therefore
\[
 s_M\circ\operatorname{ext}_j =
       (\pi_2\operatorname{Wh}^{\rm PL}(j))\circ s_N.
\]
The right side is an isomorphism by the smoothable case and three-connectivity. Because $\operatorname{ext}_j$ is onto, it and $s_M$ are both isomorphisms. The inclusion of any three-skeleton in its complex is three-connected. The assertion over real closed fields uses the same relative isotopy comparison as in Theorem~\ref{thm-concordance-collars}, now fixing the bottom and the entire side.
\end{proof}

The choice $r=2$ matters. Galvin and Nonino \cite[proof of Lemma 3.2]{GN} use $r=3$ in dimension six for $V=X\times I^2$. Their Theorem 3.4 permits this value only when $\partial V\to V$ is an isomorphism on $\pi_0,\pi_1$. For closed connected $X$ the inclusion on fundamental groups is $\pi_1X\times\Z\to\pi_1X$ and loses the entire circle factor. Thus the stated disjunction bound alone yields surjectivity in this case. The stable square also repairs the topological argument for a closed topological four-manifold $X$. Choose an absolute three-handle stage $N$ of $V$ in its interior. Such a decomposition exists by Kirby--Siebenmann \cite[Essay III, Theorem 2.1]{KS}. The remaining indices give three-connectivity and the dual indices give $\pi_i(\partial N)\cong\pi_i(N)$ for $i=0,1$. The stages of indices through three admit a compatible smoothing: the stable tangent reduction over the three-dimensional core exists since $\mathrm{TOP}/O$ is 2-connected, and its first possible obstruction has degree four. The relative product structure theorem promotes the reduction to a smoothing, including the boundary in dimension six \cite[Essay IV, Proposition 2.1 and Theorem 3.1]{KS}. In particular $s_N$ is an isomorphism also for TOP by Burghelea--Lashof. Applying the stated TOP disjunction theorem with $r=2$ gives surjectivity. The natural stable parametrized $h$-cobordism theorem applies to compact TOP manifolds with $\operatorname{Wh}^{\rm TOP}=\operatorname{Wh}^{\rm PL}$ \cite[Theorem 0.1 and Definition 1.3.2]{WJR}. Therefore the same square forces injectivity. This addresses the choice of $r$ in the cited proof and uses its TOP disjunction theorem.

\begin{proposition}\label{prop-concordance-five-stable}
For a compact connected smooth or PL five-manifold $M$, possibly with boundary, positive stabilization $\pi_0P(M)\to\pi_0P(M\times I)$ is onto. Its target is the stable component group. This also holds for the definable interpretation of any finite PL model over an o-minimal real closed field.
\end{proposition}
\noindent\emph{Proof outline.} Lift the first Whitehead obstruction by handle slides. Then realize each remaining marked-lens class in dimension five, including its framing parity, and use positive suspension to reach the corrected six-dimensional kernel.
\begin{proof}
Write $s$ for positive stabilization and $\Sigma$ for the first Hatcher--Wagoner obstruction. In dimension five every element of $\operatorname{Wh}_2(\pi_1M)$ is realized: the elementary matrix word representing it can be realized by handle slides, and the resulting identity intersection matrix permits cancellation \cite[Part I, Chapter VI, Theorem 2, p.~213]{HW}. Suspension preserves this word \cite[Part I, p.~130]{HW}. In dimension six Theorem~\ref{thm-concordance-stabilization} and its smooth proof give the corrected kernel of $\Sigma$: the map of marked lenses sends $D(M)/J(M)$ isomorphically onto that kernel. We show that every such marked class has a representative suspended from dimension five.

Choose a representative of a coefficient in $(\mathbb Z/2\oplus\pi_2M)[\pi_1M]$. Hatcher--Wagoner \cite[Part I, Chapter VII, Proposition 5, pp.~227--228]{HW} construct the requisite lens with critical indices $i,i+1$ in the range $3\le i\le n-2$. For $n=5$ use $i=3$. For one group label the two cancellations differ by the choice of Whitney disk, which prescribes its $\pi_2M$-coordinate. At the endpoint $n-i=2$ the free framing has only one direction. Instead one changes the inward normal along the Whitney arc: its choices have parameter group $\pi_1S^1=\mathbb Z$, whose image in stable $\pi_1O=\mathbb Z/2$ realizes either framing. Iterating gives the chosen finite coefficient sum. Positive suspension preserves the lower index and adds a trivial normal direction; thus on the signed marked invariant it gives the same coefficient, including the framing, by \cite[\S4.2]{Igu3}. Its class in the six-dimensional corrected quotient is exactly the class of the suspended concordance. All these operations take place in the interior and preserve the side marking.

For $y\in\pi_0P_{\rm Diff}(M\times I)$, first lift $\Sigma(y)$ to a class $x$ in dimension five. The difference $y\,s(x)^{-1}$ belongs to the kernel just realized. Multiplying its five-dimensional lift by $x$ lifts $y$. Subsequent stabilizations are isomorphisms by Theorem~\ref{thm-concordance-stabilization}. In the closed simply connected smooth case Cerf's pseudo-isotopy theorem already gives connectedness in dimension five \cite[Th\'eor\`eme I]{CerfPI}.

A PL five-manifold admits a smoothing. For the interior this follows from the stable tangent reduction through $\mathrm{PL}/O$, which is 6-connected, and the dimension-five product structure theorem; for a PL boundary use its compatible dimension-four smoothing and the relative theorem on the collared manifold \cite[Essay I, p.~39; Essay IV, Theorem 3.1]{KS}. The comparison on smooth and PL components in Burghelea--Lashof \cite[Theorem 6.1]{BL} respects composition through the common triangulated model. Both positive bends agree on TOP components: their coordinates on the bending disk differ by a homeomorphism preserving each marked boundary arc and its orientation. Isotope the arc parametrizations to the identity, extend radially to the disk and contract the remaining boundary-fixed homeomorphism by the Alexander trick. The two induced maps into the six-dimensional target thus agree after comparison to TOP, which is injective there by \cite[Theorem 6.2]{BL}. This transports surjectivity to PL. The rational PL bending model and the marked coefficient and definable comparisons used in Theorem~\ref{thm-concordance-collars} transport it to the indicated finite models. The calculation uses realization in dimension five and the corrected kernel in dimension six; determining the unstable kernel in dimension five remains a separate problem.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found and proved the results and wrote the first version; a separate instance of the same model refereed the proofs, and in an audit run of 9--10~December 2026 the same model revised the text, adding the credit to Waldhausen, Jahren and Rognes and the short accounts of the proofs. Gemini~4 Neon (Google) at extra high effort proofread the revision. Claude Opus~5.5 (Anthropic) at effort max read the paper line by line on 16~December 2026, checked each step of the proofs by hand, opened the cited statements of Armstrong, Waldhausen--Jahren--Rognes, Courte--Porcelli, Shiota, Galvin--Nonino, Igusa, Jahren, Hatcher, Lacher, Chapman--Ferry and Edwards--Kirby, reran the finite controls, and wrote the title, the abstract and this paragraph. The finite controls (exact rational arithmetic) are in the \href{https://github.com/KokunoYumeto/shapes-and-stratifications-workbench}{workbench}. No human has checked this paper, and none of it is formalized. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\small\raggedright

\endgroup
\end{document}